\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[a4paper,left=28mm,right=28mm,top=25.5mm,bottom=26mm,
            headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{microtype,booktabs,xcolor,fancyhdr,enumitem}
\usepackage[unicode,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143547}
\definecolor{accent}{HTML}{155958}
\newcommand{\paperauthor}{Luca Pezzullo}
\newcommand{\paperaffiliation}{University of Padova, Italy}
\newcommand{\paperemail}{luca.pezzullo@unipd.it}
\newcommand{\paperdate}{29 December 2026}
\date{\paperdate}
\author{\paperauthor\\\paperaffiliation\\\href{mailto:\paperemail}{\paperemail}}
\hypersetup{pdfauthor={\paperauthor},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
  pdftitle={Binary measurements for linear forms with rational weights},
  pdfsubject={Exact recovery from subset sums and rank bounds for Boolean functions},
  pdfkeywords={Subset sums, binary matrix factorization, Walsh support, fractional edge covers},
  pdflang={en-GB},pdfdisplaydoctitle=true}
\setlist[enumerate]{leftmargin=1.65em,itemsep=.25em,topsep=.35em}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\wh}{\widehat}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}

\newcommand{\cube}[1]{\{0,1\}^{#1}}

\newcommand{\HH}{\mathsf H}
\newcommand{\ts}{t_h(N)}
\title{Binary measurements for linear forms with rational weights}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{slashbigg}{002F}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{hatwide}{005E}
  \pdfglyphtounicode{hatwider}{005E}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
\fi
\begin{document}
\renewcommand{\refname}{References}
\thispagestyle{plain}
\begingroup\centering
  {\fontsize{18.1}{21.6}\selectfont\bfseries Binary measurements for linear forms\\with rational weights\par}
  \vspace{.52em}
  {\large\paperauthor\par}
  \vspace{.18em}
  {\small\textit{\paperaffiliation}\enspace\textperiodcentered\enspace
    \href{mailto:\paperemail}{\paperemail}\par}
  \vspace{.36em}
  {\small\paperdate\par}
\endgroup
\begin{quotation}\small
\noindent\textit{Preface on the use of AI.}\enspace This work was developed with extensive use of OpenAI ChatGPT. Its contributions included mathematical constructions, development and internal checking of proofs, implementation and execution of finite checks, and drafting, translation and revision of the manuscript.
\par\medskip
\noindent\textbf{Abstract.}\enspace A binary measurement returns the sum of a chosen subset of real inputs. We ask how many measurements determine one linear form on each of $N$ disjoint blocks. For integer coefficients of magnitude at most a fixed power of two $R\ge2$, we give a construction using $N+O_R(N^{(R-1)/(2R-1)})$ measurements, uniformly in the block lengths. Thus a fixed real weight $\lambda$ admits $N+o(\sqrt N)$ measurements for all $x_i+\lambda y_i$ exactly when $\lambda$ is rational. The excess over $N$ has order $N^{1/3}$ for weights $3,4,8$ and is $O(N^{2/5})$ for weight $5$. We classify certain low-degree Boolean constructions by finite enumeration. For a fixed pair of Boolean functions we determine the optimal exponent on the full cube from the Walsh support of the residual. A separate rank bound holds after arbitrary row selection and fixes the leading term for the ten-bit construction at weight $5$ with the least possible number of coordinates.
\end{quotation}

\section{The cost of a rational weight}\label{sec:intro}

How much does a coefficient cost if a measurement may only include or omit each input? For $N$ pairs of unknown real numbers let $b_\lambda(N)$ be the minimum number of fixed subset sums that determine
\[
                 x_i+\lambda y_i,\qquad 1\le i\le N,
\]
for all inputs. Arithmetic is exact. A number may occur in several measurements. The $N$ independent outputs require at least $N$ measurements. Write $e_\lambda(N)=b_\lambda(N)-N$ for the excess.

For the weight $2$, the estimate $e_2(N)=(6N)^{1/3}+O(1)$ was proved in \cite[Theorem~1.1]{P}. That paper asked for the order at weight $3$. Our first result treats all rational weights at once. For integers $h,N\ge1$ put
\[
        t_h(N)=\min\left\{t\ge h:\binom th\ge N\right\}.
\]
Throughout the paper $\binom{t}{j}=0$ for $j>t\ge0$.

\begin{thm}[Bounded integer blocks]\label{t:main}
Let $R\ge2$ be a power of two. In each of $N$ disjoint finite blocks of real inputs prescribe one linear form with integer coefficients in $[-R,R]$. All forms can be recovered using at most
\begin{equation}\label{eq:simplex}
                 N+1+\binom{t_{2R-1}(N)}{R-1}
            =N+O_R\bigl(N^{(R-1)/(2R-1)}\bigr)
\end{equation}
binary measurements. The bound is independent of the block lengths.
\end{thm}

The exponent in \eqref{eq:simplex} is strictly below $1/2$. For comparison, the mixed-difference construction in \cite[Proposition~4.1]{P} gives exponent $1-1/(1+\log_2 R)$ for this coefficient range. Both assign distinct, possibly overlapping, coordinate sets to the blocks. The gain comes from arranging that, apart from the full character and the constant, every column has just one Walsh level.

\begin{cor}[Arithmetic criterion]\label{c:qual}
For every fixed real $\lambda$,
\[
           b_\lambda(N)=N+o(\sqrt N)
                 \quad\Longleftrightarrow\quad \lambda\in\Q .
\]
For irrational $\lambda$ one has $b_\lambda(N)=2N$ for every $N$.
\end{cor}
\begin{proof}
Write $\lambda=a/b$ with $a,b$ integers and $b>0$. Apply Theorem~\ref{t:main} to $bx_i+ay_i$ with $R\ge\max\{|a|,b,2\}$ and divide the answers by $b$. For the converse, a binary matrix with fewer than $2N$ rows has a nonzero rational kernel vector. If $\lambda$ is irrational, a rational vector on which every target vanishes must be zero. Thus full input rank is necessary, as observed in \cite[Remark~2.4]{P}. Singletons suffice.
\end{proof}

\begin{thm}[Individual weights]\label{t:cases}
For $\lambda\in\{3,4,8\}$ one has $e_\lambda(N)=\Theta(N^{1/3})$. At weight $5$,
\[
              (6N)^{1/3}-O(1)\le e_5(N)\le
              1+\binom{t_{10}(N)}2+\binom{t_{10}(N)}4.
\]
In particular $e_5(N)=O(N^{2/5})$.
\end{thm}

The proof for $8$ uses a perfect coloring of the twelve-dimensional cube due to Fon-Der-Flaass \cite{FDF}. The proof for $5$ uses an explicit truth table. Section~\ref{sec:finite} compares the bounds for all reduced ratios with numerator at most eight. Section~\ref{sec:small} determines how far quadratic and certain cubic constructions can go.

The second question is how much one can save while keeping the local Boolean functions fixed. Theorem~\ref{t:entropy} gives the optimal exponent for full evaluation tables, even with a prescribed growth rate for the number of coordinates. Theorem~\ref{t:cut} treats arbitrary selections of rows. These results concern specified classes of constructions. In particular we leave open whether $e_5(N)$ has order $N^{1/3}$.

\paragraph{Related work.}
Writing the matrix of desired outputs as a real decoder times a binary matrix places the question in matrix factorization with one binary factor \cite{SHL,KT}. Here the target matrix is prescribed and the inner dimension may exceed its rank. The optimization concerns precisely this excess. The proof of Theorem~\ref{t:entropy} uses the projection principle behind Shearer's inequality \cite{CFGS} and fractional cover bounds for joins \cite{AGM}. The connection to this principle comes from bounding a union of Walsh supports by the residual rank. Our finite exclusions use modular degrees of Boolean functions, a subject studied more broadly in \cite{Sun}.

\section{Rank and characters}\label{sec:rank}

If $W$ is the target matrix and $M$ is the binary measurement matrix, exact recovery means $\ker M\subseteq\ker W$. Equivalently $W=DM$ for some real matrix $D$. This follows by defining $D$ on the image of $M$ and extending linearly. One may therefore retain a basis of the rows of $M$ and reconstruct the omitted readings.

\newpage
\begin{lem}[Residual space, {\cite[Section~2]{P}}]\label{l:rank}
For $N$ pairs allow different fixed weights $\lambda_i>1$. Write $M=[X\ Y]$ in the order of the $x$ and $y$ variables and let $Z_i=Y_i-\lambda_i X_i$ for the corresponding columns. Recovery is possible exactly when the $X_i$ are independent modulo $E=\Span\{Z_1,\ldots,Z_N\}$. In that case, with $r=\dim E$,
\begin{equation}\label{eq:rank}
      \rank M=N+r,\qquad
      N\le V(r):=\binom{r+1}2+\binom{r+2}3.
\end{equation}
In particular the excess is at least $r_-(N):=\min\{r\ge0:V(r)\ge N\}=(6N)^{1/3}+O(1)$.
\end{lem}
\begin{proof}
With $u_i=x_i+\lambda_i y_i$ the observations are $Xu+Zy$. Since $u$ and $y$ are free, the map $u\mapsto Xu+E$ must be injective, which also suffices. Column operations give $\rank M=\rank[X\ Z]$. On the four distinct entries $0,1,-\lambda_i,1-\lambda_i$ of a possible residual column, the corresponding $X_i$ entry is respectively $0,0,1,1$. Interpolate these values by a polynomial of degree at most three with zero constant term. Modulo $E$ the linear term disappears. Products, taken entrywise, of two or three basis elements of $E$ span all the remaining classes. Counting with repetitions gives \eqref{eq:rank}. The leading term of $V$ is $r^3/6$.
\end{proof}

For a function $f$ on $\cube h$ let
\[
  \chi_S(u)=(-1)^{\sum_{j\in S}u_j},\qquad
  \wh f(S)=2^{-h}\sum_{u\in\cube h}f(u)\chi_S(u),\qquad S\subseteq[h]=\{1,\ldots,h\}.
\]
Write $W_f(S)=2^h\wh f(S)$. The characters form an orthonormal basis for uniform measure. The maximum size of a set in the Walsh support equals the real multilinear degree since $\chi_{\{j\}}(u)=1-2u_j$. We write $\chi$ for the full character when the dimension is clear.

\begin{lem}[Label construction]\label{l:label}
Fix coprime integers $a>b>0$. Suppose $H,J:\cube h\to\{0,1\}$ satisfy
\begin{equation}\label{eq:pair}
  \wh H([h])\ne0,\qquad F=aH-bJ,\qquad d=\deg F<h.
\end{equation}
For $t\ge t_h(N)$ choose $N$ injections $\phi_i:[h]\to[t]$ with distinct image sets $S_i$. In block $i$, evaluate $H,J$ on the indicated coordinates, allowing a fixed complement of any of the local bits. These columns on the full $t$-cube recover all outputs of weight $a/b$. If $r$ is the dimension of the span of the resulting $F_i$, a row basis has size $N+r$ and
\[
              r\le\sum_{j\in L}\binom tj,\qquad
     L=\{|A|:\wh F(A)\ne0\}.
\]
In particular $e_{a/b}(N)=O_{h,d}(N^{d/h})$.
\end{lem}
\begin{proof}
The coefficient at $S_i$ of the reading function on the cube is
$\pm\wh H([h])(x_i+(a/b)y_i)$. Indeed $a\wh H([h])=b\wh J([h])$, and each other label misses a variable in $S_i$. Bit complements change the two full coefficients by the same sign. The residual columns in Lemma~\ref{l:rank} are $-F_i/b$. Their Walsh levels belong to $L$. Finally $\ts=(h!N)^{1/h}+O_h(1)$ by the bounds on the product $t(t-1)\cdots(t-h+1)$.
\end{proof}

The same proof allows different local pairs and weights at fixed $h$ if $L$ is replaced by the union of their level sets. Also, the coefficients $H,J$ are determined pointwise by $F$, whose possible values are $0,-b,a,a-b$. Interpolating $H$ on these values gives
\begin{equation}\label{eq:3d}
                              h\le 3d.
\end{equation}

\subsection{A uniform construction for bounded blocks}
\begin{proof}[Proof of Theorem~\ref{t:main}]
Let $2^m=2R$, $h=2R-1$, and index the $h$ bits by nonzero vectors $z\in\F_2^m$. Define $L(u)=\sum_{z\ne0} u_z z$ in $\F_2^m$. For each integer $|v|\le R$ choose a sign function $s_v$ on $\F_2^m$ equal to $+1$ at $R+v$ points. Its mean is $v/R$.

Each nontrivial character indexed by $w\ne0$ pulls back under $L$ to the character on $\{z:w\cdot z=1\}$, of size $R$. This is the constant-weight property of the binary simplex code. Multiplication by $\chi$ complements the support index. Hence the Boolean function
\[
         B_v(u)=\frac{1+\chi(u)s_v(L(u))}{2}
        =\frac12+\frac{v}{2R}\chi(u)+\sum_{|A|=R-1} c_{v,A}\chi_A(u)
\]
has the required single lower nonconstant level.

Assign different $h$-subsets of $[t_h(N)]$ to the blocks. Within each label use $B_v$ for every input of coefficient $v$. The Walsh coefficient at the label gives the desired form divided by $2R$. All columns lie in the span of the constant, the $N$ full label characters and the level $R-1$ characters. Retaining a row basis proves the result.
\end{proof}

\begin{rem}
For nonzero $\lambda$ we have $b_{1/\lambda}(N)=b_\lambda(N)$ by exchanging the two inputs and rescaling. Complementing each $y$ column and reading the sum of all the $y_i$ gives $|b_{-\lambda}(N)-b_\lambda(N)|\le1$. In fact the modified readings minus that extra sum simulate the old ones at $(x,-y)$. The weights $0,1$ cost $N$. The weight $-1$ costs $N+1$ because the row space of the differences contains no nonzero binary row.
\end{rem}

\section{Short Boolean constructions}\label{sec:finite}

We first prove Theorem~\ref{t:cases}. The witnesses for weights $3,4,5$ are specified below. All bit strings representing tables are hexadecimal integers read from left to right with the most significant digit first. The value at $(u_0,\ldots,u_{h-1})$ is bit $\sum_j2^ju_j$ of that integer, counting from the right starting at zero.

\subsection{Six bits for weights three and four}

Use local indices $1,\ldots,6$. For $a\in\{2,3,4\}$ put
\[
 P_a(u)=\frac12\sum_{i<j} w^{(a)}_{ij}(u_i\oplus u_j),\qquad
 H=\ind_{\{P_a\ge a\}},\qquad J=1-P_a+aH,
\]
where $\oplus$ denotes addition modulo two. For $a=2$ give the three pairs $12,34,56$ weight two and all others weight zero. For $a=3,4$ the edge weights are as follows.
\begin{center}\small
\setlength{\tabcolsep}{3.25pt}
\begin{tabular}{@{}c*{15}{r}@{}}
\toprule
$a$&12&13&14&15&16&23&24&25&26&34&35&36&45&46&56\\
\midrule
3&$-1$&$-1$&1&2&$-1$&$-1$&1&$-1$&2&$-2$&2&2&1&1&2\\
4&2&2&$-2$&$-2$&2&$-2$&2&$-2$&2&$-2$&2&2&2&2&2\\
\bottomrule
\end{tabular}
\end{center}
For clarity, counting the 64 inputs by parity gives the following multiplicities in the order $0,1,a,a+1$. The row totals account for the entire cube.
\begin{center}
\begin{tabular}{@{}crrc@{}}
\toprule
$a$ & Even inputs & Odd inputs & $W_H([6])$\\
\midrule
2 & $(8,0,24,0)$ & $(0,24,0,8)$ & $16$\\
3 & $(6,14,6,6)$ & $(12,2,18,0)$ & $-6$\\
4 & $(12,0,20,0)$ & $(0,20,0,12)$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
Thus $J$ is binary. As $u_i\oplus u_j=(1-\chi_{\{i,j\}})/2$, the residual $aH-J=P_a-1$ uses only levels zero and two. Even for a mixture of the three weights Lemmas~\ref{l:rank} and~\ref{l:label} give excess between $r_-(N)$ and
\begin{equation}\label{eq:six}
             1+\binom{t_6(N)}2=(90N)^{1/3}+O(N^{1/6}).
\end{equation}

\subsection{Twelve bits for weight eight}
Use a partition of the $12$-cube into two classes with neighbor counts
$\left(\begin{smallmatrix}3&9\\7&5\end{smallmatrix}\right)$, supplied by Fon-Der-Flaass \cite[Theorem~2]{FDF}. We use the coordinates of \cite[Section~5.5]{KV}. The last entry is fixed by the row sum $12$ and agrees with \cite[Theorem~2]{FDF}. Let $\sigma$ take values $-1,+1$ on the two classes, respectively. Counting edges between the classes gives sizes $1792$ and $2304$, so $\E\sigma=1/8$.

For the adjacency operator $A$, one has $A\sigma=2-4\sigma$ and $A(\sigma-1/8)=-4(\sigma-1/8)$. Flipping a single coordinate gives $A\chi_S=(12-2|S|)\chi_S$. Thus the nonconstant Walsh support of $\sigma$ is on level eight. Put
\[
                    H=(1+\chi\sigma)/2,\qquad J=(1+\chi)/2 .
\]
The full coefficients are $1/16$ and $1/2$. Consequently $8H-J$ has only a constant and level four. We get
\begin{equation}\label{eq:eight}
              r_-(N)\le e_8(N)\le1+\binom{t_{12}(N)}4.
\end{equation}
The program \texttt{templates.py} independently checks all neighbor counts of the chosen partition. Only the existence theorem is needed for \eqref{eq:eight}.

\subsection{Ten bits for weight five}
Number the bits from $0$ to $9$. Set
\[
 T=\sum_{i=0}^7(-1)^i u_i,\qquad s=u_8-u_9,\qquad
 J=\ind_{\{T^2+Ts+s^2\equiv1\pmod{5}\}} .
\]
The truth table of $H$ is the concatenation of the four lines below.
\begin{center}
\small\ttfamily
e8c0f001ee404013a8e820002100030b88c1a8850800101109030045110b51df\\
ffcfff8fee44cedffdfffffff555cfdfddc5bf850c041f15dd03fff7dd0fdfdf\\
fbfbf0bbefffc0bba8f82030a1fda3bbfbf3aaafffffffbffb732277f1fff3ff\\
fb8ad088a200c09088080010a1158311d0c0008400041715c8020277800f0317
\end{center}
With $F=5H-J$ the unnormalized full sums of $H,J$ are $-50,-250$ and $W_F(\varnothing)=2048$. The table lists the counts of nonzero absolute Walsh sums of $F$ at positive levels.
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Level & 64&128&192&256&1024& Total\\
\midrule
2 &0&12&16&16&1&45\\
4 &120&42&28&20&0&210\\
\bottomrule
\end{tabular}
\end{center}
These are finite identities. To reproduce them, start with the vector of $1024$ values of $F$. For each of the ten bit positions, replace every pair of entries differing in that bit, zero bit first, by their sum and difference. Each step performs the character sum over one coordinate. The resulting vector has the counts displayed above and $768$ zeros. The two programs \texttt{templates.py} and \texttt{rank\_checks.py} verify the support by this transform and by direct character summation, respectively. Every four-set occurs. Lemma~\ref{l:label} now proves the weight-five bound and completes Theorem~\ref{t:cases}.

\subsection{Other small rational weights}\label{sec:arrays}
We record certificates for all reduced ratios with numerator at most eight. If $\sigma$ on $h$ bits has values $\pm1$, mean $v/D$, and vanishing coefficients on levels $1$ through $s$, set $B_v=(1+\chi\sigma)/2$. Its full coefficient is $v/(2D)$, and after removing the full term its degree is at most $h-s-1$. Given two such functions with the same $D$, the choice $H=B_b,\ J=B_a$ works for $a/b$.

One can verify the vanishing by projecting the set of negative inputs onto any $s$ coordinates. Every pattern must occur equally often. Indeed the pattern indicators are spanned by the characters on those coordinates, and conversely. This is the binary orthogonal array condition for a nonempty set. We also use the extension
\[
             \sigma'(u,0)=\sigma(u),\qquad \sigma'(u,1)=\sigma(1-u).
\]
Each even character keeps its index and each odd character gains the last index. Vanishing through level four thus gives vanishing through level five, with the same mean.

\begin{prop}[Finite certificates]\label{p:arrays}
For each row of the following table and each listed $v$ there is a Boolean function $B_v$ on $h$ bits whose full coefficient is $v/(2D)$ and whose other levels are at most $d$.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
Initial bits & $D$ & $v$ & Extension & $h$ & $d$\\
\midrule
7 &8& $0,1,2,3,4,5,6,8$ & no &7&3\\
9 &8& $0,1,2,3,4,8$ & yes &10&4\\
10&16& $0,1,\ldots,8,16$ & yes &11&5\\
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
The masks in \texttt{templates.py} specify the negative inputs. For seven bits the check uses each of the $\binom73$ projections on three positions. For nine and ten bits it uses all projections on four positions. For each mask the check counts exactly $2^{n-1}(1-v/D)$ negative inputs, where $n$ is the initial dimension, and equal multiplicities in each projection. For instance, for $n=9$, $v/D=3/8$, there are $160$ negative inputs with multiplicity ten in each pattern. Apply the extension where indicated and the preceding character calculation. The certificates can be checked without reproducing any search.
\end{proof}

Negating the sign realizes negative $v$. As in Theorem~\ref{t:main}, the last row gives excess $O(N^{5/11})$ simultaneously for blocks with arbitrary integer coefficients of magnitude at most eight. For pairs, the following are upper exponents $\beta$ with $e_\lambda(N)=O(N^\beta)$, updated to include the ten-bit weight-five construction.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Reduced weights $\lambda$ & $\beta$ & Matching lower exponent\\
\midrule
$2,3,4,8$ & $1/3$ & yes\\
$3/2,4/3,5,8/3$ & $2/5$ & open\\
$5/2,5/3,5/4,6,6/5,8/5$ & $3/7$ & open\\
$7/b\ (1\le b\le6),\ 8/7$ & $5/11$ & open\\
\bottomrule
\end{tabular}
\end{center}
For $N=10^6$ the lower bound is $180$ extra readings. The six-bit construction gives $529$ for weight $3$ or $4$. For weight $8$ the twelve-bit bound gives $8856$, while the seven-bit estimate $\sum_{j=0}^3\binom{28}j$ gives $3683$. The seven-bit family also gives $3683$ for weight $5$, compared with $9109$ from the ten-bit bound. An improvement in exponent can take effect well beyond this range.

\newpage
\begin{ex}[One million pairs]\label{ex:finite}
For weights $5$ and $8$ the seven-bit estimate can be lowered further to $3226$. For $v=1,5,8$ the signs in the first row of Proposition~\ref{p:arrays} are invariant under complementing all seven bits, as the masks verify. Thus $B_v$ has only levels $0,1,3$ below the full term. Take any $10^6$ labels from the following disjoint families. Here $A+\binom{[m]}j$ denotes all unions of $A$ with a $j$-subset of $[m]$.
\[
 \binom{[27]}7,\qquad
 \{28\}+\binom{[23]}6,\qquad
 \{28,24\}+\binom{[18]}5,\qquad
 \{28,24,19\}+\binom{[18]}4 .
\]
They contain $1\,000\,605$ labels in all. Triples avoiding $28$ lie in $[27]$. Those containing $28$ but avoiding $24$ use two further indices in $[23]$. Those containing both $28$ and $24$ use a third index in $[19]$. Hence the number of characters needed for the residual is at most
\[
             1+28+\binom{27}3+\binom{23}2+19=3226 .
\]
This bound also holds if the two weights are mixed.
\end{ex}

\section{How far can low degree go?}\label{sec:small}

For a reduced ratio $a/b>1$ let $h_d(a/b)$ be the largest $h>d$ for which \eqref{eq:pair} holds with $\deg(aH-bJ)\le d$. Set $h_d=0$ if there is no such $h$. In this definition $d$ is a budget. A bound on $h_d$ constrains the local functions. Arbitrary measurement matrices may do better.

For $f$ on $k$ bits write
$\Delta_k f=\sum_u(-1)^{k-|u|}f(u)$, where $|u|$ counts the ones. This is the coefficient of the full monomial in its multilinear representation. A nonzero full difference implies that, for each fixed choice of $j$ coordinates, some face on these coordinates has nonzero $j$-th difference. This follows by summing those face differences with alternating signs over the other coordinates. On every $(d+1)$-face we have $a\Delta_{d+1}H=b\Delta_{d+1}J$. A nonzero such difference forces
\begin{equation}\label{eq:num}
                             a\le 2^d ,
\end{equation}
since $a$ divides the difference of $J$ and either sign occurs $2^d$ times. More generally, each coefficient of $J$ of degree above $d$ is divisible by $a$ and each such coefficient of $H$ is divisible by $b$.

\begin{thm}[Low-degree classification, with finite computation]\label{t:small}
For $d=2$ the values of $h_d$ are six at $2,3,4$, four at $3/2,4/3$, and zero otherwise. For $5\le a\le8$,
\[
              h_3(a/b)=
               \begin{cases}
                 5 & \text{if }7\in\{a,b\},\\
                 7 & \text{otherwise}.
               \end{cases}
\]
For $a>8$ one has $h_3(a/b)=0$.
\end{thm}

\subsection{Quadratic residuals}
By \eqref{eq:3d}, \eqref{eq:num} and the six-bit witnesses it remains to consider the two nonintegral weights. Set $P=aH+b(1-J)$ with alphabet $\cA=\{0,b,a,a+b\}$. Then $H=\ind_{\{P\ge a\}}$. On four bits $(x,y,v,w)$, putting $s=x+y+v+w$, use
\[
 P_{3/2}=2(v+w+xy-xv-yw)+yv+xw-vw,\qquad P_{4/3}=s(4-s).
\]
Evaluation at the sixteen vertices gives only allowed values, with $\Delta_4 H$ equal to $2,6$ respectively. Recover $J=1-(P-aH)/b$.

If a construction existed on five or more bits, a five-face would have $\Delta_5 H\ne0$. All four values of $P$ would occur on this face. Otherwise interpolation on at most three points makes $H$ a polynomial of degree at most two in $P$, hence of degree at most four in the bits. Flip bits to put a zero at the origin and permute the coordinates to sort the singleton values into nondecreasing order. These operations preserve nonvanishing.

Starting with $P(0)=0$, extend a table $g$ on $n$ bits to $g(x)+zL(x)$ with $L$ affine. Set the value of the new face at zero to any allowed $c$ at least as large as the last old singleton when $n>0$. Choose its values $v_i$ at the old unit vectors freely from $\cA$. Necessarily
\[
                  L(x)=c+\sum_{i=1}^n(v_i-g(e_i)-c)x_i .
\]
Keep the extension exactly when the whole face takes allowed values. Each normalized table is obtained once, because its restriction and these new entries are uniquely determined. No division by orbit sizes is involved.
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$a/b$ & $n=0$ & 1 & 2 & 3 & 4 & 5 & $\Delta_5 H\ne0$\\
\midrule
$3/2$ &1&4&40&362&1558&4363&0\\
$4/3$ &1&4&40&326&1391&4072&0\\
\bottomrule
\end{tabular}
\end{center}
The last column counts five-bit tables passing the full-difference test. The program \texttt{low\_degree.py} also enumerates the tables in dimensions four and five by assigning values on singletons and pairs. For $|S|\ge3$, identifying a subset with its indicator, the identity
\[
     P(S)=\sum_{\{i,j\}\subseteq S}P(\{i,j\})-(|S|-2)\sum_{i\in S}P(\{i\})
\]
follows by expanding the quadratic with $P(0)=0$. This recovers the last two table counts and both zeros independently of the affine extension.

\subsection{Cubic residuals and four-dimensional faces}

For existence on seven bits when $7\notin\{a,b\}$, use the first row of Proposition~\ref{p:arrays}. On five bits choose $8-v$ antipodal pairs out of sixteen, and a sign equal to $-1$ on those pairs and $+1$ elsewhere. Its mean is $v/8$ and its first level vanishes. The construction of Section~\ref{sec:arrays} therefore gives degree at most three for all the required five-bit examples.

For the upper bounds, let $B$ be either $J$ with modulus $m=a$, or $H$ with modulus $m=b$ when $b\ge5$. Its full difference is nonzero and its multilinear coefficients of degree at least four vanish modulo $m$. No division in $\Z/m\Z$ will be required. Split its inputs into four inner bits $x$ and $h-4$ outer bits $y$. Flipping outer bits and, if necessary, replacing $B$ by $1-B$ allows us to assume
$\Delta_4 B(\cdot,0)>0$. These operations preserve the modular degree bound.

Consider the $2^{16}$ possible four-bit tables. For a table let $r$ be its integer fourth difference, $C$ the vector of its four cubic coefficients modulo $m$, and $Q$ the vector of its six quadratic coefficients modulo $m$. For a candidate $B$ the slices $B(\cdot,y)$ must satisfy
\begin{equation}\label{eq:slice}
 r(y)\equiv0\pmod m,\qquad C(y)=C(0),\qquad
 Q(y)=Q(0)+\sum_{j=1}^{h-4} y_j w_j\quad \text{in }(\Z/m\Z)^6 .
\end{equation}
Indeed, a cubic inner monomial multiplied by any outer bit, or a quadratic one by at least two distinct outer bits, has degree at least four.

Group the tables with $m\mid r$ by $C$ and keep only groups with some $r>0$. Within every retained group, the map to $Q$ is injective by the finite check below. Thus each $w_j$ must be nonzero. A zero direction would make every pair of slices differing just in bit $j$ identical, contradicting the nonzero full difference of $B$.

\newpage
\begin{lem}[Finite slice check]\label{l:slice}
In each retained group $Q$ identifies the table. The numbers of direction multisets of lengths $k=0,\ldots,4$ satisfying \eqref{eq:slice}, summed over all positive starting tables, are
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$m$ & $k=0$ & 1 & 2 & 3 & 4\\
\midrule
5 & 560&7280&4704&448&0\\
6 & 120&520&320&40&0\\
7 & 16&16&0&0&0\\
8 & 1&1&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
\end{lem}
\begin{proof}
Here are full enumeration instructions. For each of the $65536$ masks on sixteen values, compute the coefficient at an index $I$ as $\sum_{A\subseteq I}(-1)^{|I|-|A|}B(A)$ for $|I|\ge2$. Form the groups just specified and compare the number of tables with the number of distinct $Q$ vectors in each. The retained group sizes, written as size raised to multiplicity, are
\[
\begin{array}{c|l}
5 & 4^{96},\,8^{64},\,26^{16}\\
6 & 2^{32},\,4^{24},\,8^{8},\,16^1\\
7 & 2^{16}\\
8 & 2^1 .
\end{array}
\]
For each starting table with $r>0$, set $q=Q(0)$ and let $S$ be the set of all $Q$ vectors of its group. The allowable single directions are the nonzero elements of $S-q$. Start with the empty list and the set of attained vertices $U=\{q\}$. For each next direction $w$, retain the extension if $U+w\subseteq S$, then replace $U$ by $U\cup(U+w)$. This tests exactly the new subset sums. Repetition of directions is allowed. Stop after four steps. One may impose nondecreasing order on the list since the outer coordinates can be permuted.

In \texttt{low\_degree.py} one implementation uses successive differences and ordered lists. A list with multiplicities $n_i$ contributes $\prod_i n_i!$ to an accumulator divided at depth $k$ by $k!$. A second uses direct alternating sums and sorted multisets of neighbors $v_i=q+w_i$. Once all length-$(k-1)$ submultisets have passed, the only new test is $\sum_i v_i-(k-1)q\in S$. The two computations give the displayed counts and check injectivity separately.
\end{proof}

A valid list for more outer variables would restrict to a valid list of any shorter length. Thus $m=5,6$ force $h\le7$ and $m=7$ forces $h\le5$. Positive counts alone would not prove existence.

\subsection{The exceptional modulus eight}
It remains to show that $a=8$ forces $h\le7$. With $B=J$ the sole group has the two parity tables, whose fourth differences are $\pm8$. Their quadratic vectors differ by a nonzero element of order two modulo eight. Every outer direction therefore exchanges the tables, so $2J-1=\pm\chi$. Since $b$ is odd, $U=2H-1$ satisfies
\[
              U=P+\eta\chi,\qquad \deg P\le3,\qquad 8\eta=\pm b.
\]
Only $h=8,9$ need exclusion by \eqref{eq:3d}. Write $c_S=8\wh U(S)$. On a three-face with other bits zero, summing $U$ with alternating signs gives $c_S+8\eta$ for a triple $S$. This sum is even. Hence every such $c_S$ is an odd integer. Parseval gives $\sum_S c_S^2=64$, excluding the $84$ triples for $h=9$.

\newpage
When $h=8$, twice the alternating sum on a two-face indexed by $T$ gives
\[
                  c_T+\sum_{S\supset T,\ |S|=3}c_S+8\eta\in4\Z .
\]
The six triple terms are odd, and so is $8\eta$. Thus all $28$ pair coefficients are odd integers too. Together with the $56$ triples they contradict the same Parseval identity. This proves Theorem~\ref{t:small}.

At the remaining small numerators, $h_3(2)=h_3(3)=9$. For $2$ use the majority of three parity bits on disjoint triples, as in the six-bit construction with triples in place of pairs. For $3$ the nine-bit masks in \texttt{templates.py} have full sums $-12,-36$ and cubic residual. For $4,3/2,4/3$ the results here give $7\le h_3\le9$.

\section{Rank limits for a fixed pair of Boolean functions}\label{sec:limits}

Fix a pair $H,J$ satisfying \eqref{eq:pair}, with actual residual degree $d$. A label is an injection $\phi:[h]\to[t]$ with optional bit complements. We always require the $N$ image sets to be distinct. First we count the rank of the full evaluation table, equivalently the cost of retaining a row basis. We then allow any subset of the rows that still determines all $N$ outputs. This second operation can discard part of the residual space.

\subsection{The full evaluation table}

Let $\cE=\{A\ne\varnothing:\wh F(A)\ne0\}$ and $p(A)=\sum_{j\in A}p_j$. These sets cover $[h]$, because $H$ is a function of $F$ and depends on every coordinate. Define
\begin{equation}\label{eq:alpha}
 \alpha_\tau=\min\left\{\max_{A\in\cE}p(A):
               \sum_{j=1}^h p_j=1,\quad 0\le p_j\le\tau\right\},
       \qquad 1/h\le\tau\le1 .
\end{equation}
The value $\alpha_1$ is the reciprocal of the fractional edge cover number of $([h],\cE)$. Indeed, dividing an optimal $p$ by $\alpha_1$ gives a maximum fractional vertex packing, by normalization in the reverse direction, and linear programming duality identifies its value with the minimum fractional cover. The proof below also works with the coordinate caps in \eqref{eq:alpha}.

\begin{thm}[Full-table exponent]\label{t:entropy}
With arbitrary $t$, the smallest possible full-table residual rank $r$ satisfies
\[
                        \min r=\Theta(N^{\alpha_1}).
\]
More generally, for fixed $\tau\in[1/h,1]$ and $C\ge1$, every family with $t\le C N^\tau$ has $r\ge c N^{\alpha_\tau}$ for a constant $c>0$ depending only on the local pair, weight and $C$. There are families with $t\le 2hN^\tau$ and $r=O(N^{\alpha_\tau})$.
\end{thm}

\begin{proof}
A basis of $r$ residual columns contains at most $|\cE|r$ distinct nonconstant Walsh characters in the union of its supports. Every column has support contained in this union together with the constant. Since an injection sends distinct local characters to distinct global ones and complements only change signs, the number of ordered projections of the labels onto any $A\in\cE$ is at most $h!\,|\cE|r$.

Choose a label tuple $\Phi=(\phi(1),\ldots,\phi(h))$ uniformly among the $N$ tuples. For $N>1$, using entropy in the same base as the logarithm, let
\[
      p_i=\frac{\HH(\Phi_i\mid\Phi_1,\ldots,\Phi_{i-1})}{\log N}.
\]
The chain rule gives $\sum_i p_i=1$. Conditioning on just the earlier indices in $A$ can only increase the conditional entropies. Thus
\begin{equation}\label{eq:chain}
        p(A)\log N\le\HH(\Phi_A)\le\log(h!\,|\cE|r).
\end{equation}
This is the entropy argument for projection bounds \cite{CFGS,AGM}, applied after the rank estimate on the supports. Without a cap it proves $r\ge N^{\alpha_1}/(h!\,|\cE|)$.

With the stated cap on $t$, each $p_i$ is at most $\tau+\log C/\log N$. Trim to $\tau$ and redistribute the removed mass among the remaining coordinates up to the cap. This is possible since $h\tau\ge1$. No set mass increases by more than $h\log C/\log N$. Hence $\max_A p(A)\ge\alpha_\tau-h\log C/\log N$, giving the lower bound. If $N=1$ the residual is nonconstant and the estimate holds directly.

Conversely, for optimal $p$ give position $i$ a disjoint pool of $\lceil N^{p_i}\rceil$ coordinates. Choose any $N$ tuples from their product of size at least $N$. The image sets are distinct and counting characters gives
\[
                  r\le1+\sum_{A\in\cE}\prod_{i\in A}\lceil N^{p_i}\rceil
                          \le1+2^h|\cE|N^{\alpha_\tau}.
\]
Also $t\le 2hN^\tau$.
\end{proof}

\begin{cor}[Realization by products of signs]\label{c:lift}
One has $1/3\le\alpha_1\le d/h$. There is another Boolean pair for the same weight on $Q$ bits with full coefficient nonzero and residual degree at most $Q\alpha_1$, for some positive integer $Q$. In particular, if $\alpha_1=1/3$, a pair attaining equality in \eqref{eq:3d} exists, possibly at higher degree.
\end{cor}
\begin{proof}
Uniform $p$ gives the upper estimate. Introducing a variable for the maximum in \eqref{eq:alpha} gives a rational linear program with a rational optimum $p_i=m_i/Q$. Let $I$ be the set of positive $m_i$. Fix the other bits so that $H$ on $I$ still has nonzero full coefficient. Indeed the coefficient on $I$, viewed as a function of the fixed bits, has full coefficient $\wh H([h])\ne0$. Replace the sign $(-1)^{u_i}$ for $i\in I$ by a product of $m_i$ fresh signs on disjoint sets. A surviving character from $A$ has new size $\sum_{i\in A}m_i$, so the residual degree is at most $Q\alpha_1$. The full coefficient of the restricted $H$ becomes the full coefficient on $Q$ bits. Apply \eqref{eq:3d}.
\end{proof}

\subsection{When a subset of rows suffices}

For $D\subseteq\cube t$ let $r_D$ be the dimension of the span of the residual columns restricted to $D$. Assume the restricted readings determine all targets. Their row rank is then $N+r_D$. Define
\[
             L_{h-1}(t)=\sum_{j=0}^{h-1}\binom tj,\qquad
             q=\#\{A\in\cE: |A|=d\}.
\]

\begin{thm}[Rank after selecting rows]\label{t:cut}
For every such $D$,
\begin{equation}\label{eq:anchor}
         \binom{t}{h-d} r_D\ \ge\ q\bigl(N-L_{h-1}(t)\bigr)_+ ,
           \qquad z_+=\max\{z,0\}.
\end{equation}
Consequently $r_D=\Theta(N^{d/h})$ whenever $t=O(N^{1/h})$. If $q=\binom hd$ and $t=t_h(N)$, then uniformly over the choices of labels, bit complements and admissible rows,
\begin{equation}\label{eq:lead}
       r_D=\frac{(h!)^{d/h}}{d!}N^{d/h}+O_h(N^{(d-1)/h}).
\end{equation}
\end{thm}

\begin{proof}
Inside the real functions on $D$ let $P$ be the space of restrictions of polynomials of degree at most $h-1$. Its dimension is at most $L_{h-1}(t)$. By Lemma~\ref{l:rank} the $N$ restricted $H_i$ are independent. We can retain at least $(N-L_{h-1}(t))_+$ of them independent modulo $P$. There each is a nonzero multiple of the corresponding $\chi_{S_i}$.

For every retained label and every degree-$d$ Walsh term of its full residual $F_i$, let $A\subseteq S_i$ denote the index of the term and put $B=S_i\setminus A$. On $D$,
\begin{equation}\label{eq:extract}
                     \chi_B F_i\equiv\wh{F_i}(A)\chi_{S_i}\pmod P .
\end{equation}
In fact $A$ is the only $d$-subset of $S_i$ disjoint from $B$. Every other term produces a character of degree below $h$ under multiplication by $\chi_B$, since character indices combine by symmetric difference. The coefficient in \eqref{eq:extract} is taken on the full cube, before restriction.

For any fixed $B$ each label contributes at most once. The products in \eqref{eq:extract} corresponding to this $B$ are independent modulo $P$. Multiplication by a common character followed by passage to the quotient has image dimension at most $r_D$ on the residual span. Counting first by labels and then by the $\binom{t}{h-d}$ choices of $B$ proves \eqref{eq:anchor}. No orthogonality on $D$ is assumed.

Here $L_{h-1}(t)=o(N)$ for $t=O(N^{1/h})$. Counting characters up to level $d$ gives the upper bound. For minimal $t$ we have $N=\binom th-O_h(t^{h-1})$. With full top support insert
\[
        \binom hd\binom th\bigg/\binom{t}{h-d}
                       =\binom{t-h+d}{d}
\]
in \eqref{eq:anchor}. This sandwiches $r_D$ between $t^d/d!-O_h(t^{d-1})$ and $t^d/d!+O_h(t^{d-1})$. Substituting $t=(h!N)^{1/h}+O_h(1)$ proves \eqref{eq:lead}.
\end{proof}

\begin{cor}[The ten-bit pair]\label{c:ten}
For the weight-five pair of Section~\ref{sec:finite} the optimal exponent on the full cube is $2/5$, with arbitrary coordinate count. If $t=t_{10}(N)$, any admissible row selection satisfies
\[
                r_D=\frac{(10!)^{2/5}}{24}N^{2/5}+O(N^{3/10}).
\]
For this pair a construction with $r_D=O(N^{1/3})$ would require $t=\Omega(N^{1/9})$.
\end{cor}
\begin{proof}
Every coordinate occurs in $84$ of the $210$ four-sets, all of which occur in the support. Their average $p$-mass is $84/210=2/5$ for every $p$, and uniform $p$ attains this maximum. Apply Theorems~\ref{t:entropy} and \ref{t:cut}. Finally \eqref{eq:anchor} would give $N=O(t^9+t^6N^{1/3})$. At least one of these two terms must be bounded below by a positive constant times $N$.
\end{proof}

The same argument gives the leading constant $90^{1/3}$ for the six-bit constructions at weights $3,4$ with minimal $t$, since all their edges have nonzero weight. These constants depend on the constructions. For example, with $10N$ coordinates one can give each weight-five label its own ten bits. All four output pairs $(H,J)$ occur, since otherwise $H$ could be interpolated quadratically in $F$, contradicting $10>2\cdot4$. Thus arbitrary row selection on disjoint labels can realize any binary measurement matrix up to repeated rows.

\newpage
\subsection{An exact trade-off for a five-bit pair}\label{sec:example}
For one fixed pair we can determine the optimal exponent for every coordinate budget even when rows may be discarded. On five bits set
\[
 A=\chi_{\{1,2\}},\enspace B=\chi_{\{3,4\}},\enspace C=\chi_{\{5\}},\enspace
 P=(3-A-B-C)/2,\enspace H=\ind_{\{P\ge2\}},\enspace J=1-P+2H.
\]
Then $J$ is binary and $F=2H-J=P-1$. The identity
$4H=2-A-B-C+ABC$ shows that the full coefficient is nonzero.

\begin{prop}\label{p:example}
For this pair and $1/5\le\tau\le1$, any admissible row selection with $t=O(N^\tau)$ has
\[
          r_D=\Omega(N^{\beta(\tau)}),\qquad
          \beta(\tau)=\max\{1/3,(1-\tau)/2\}.
\]
Full tables with $t=O(N^\tau)$ achieve the matching upper bound.
\end{prop}
\begin{proof}
The three nonconstant supports of $F$ partition the coordinates into groups of sizes $2,2,1$. Under the cap in \eqref{eq:alpha} their maximum mass is at least $1/3$ and at least $(1-\tau)/2$. Assign the singleton mass $\min(\tau,1/3)$ and distribute the rest equally over the four other positions. This is feasible because $\tau\ge1/5$. Theorem~\ref{t:entropy} gives the upper bound.

For the lower bound on restricted rows, let $E$ be the residual span on $D$ and $r=\dim E$. Directly from the formulas,
\[
                     2H=2F+(F^2-F)C .
\]
This holds for every label, with $C$ becoming a signed single-coordinate character. Modulo $E$, all the $H_i$ therefore lie in a sum of at most $t$ spaces obtained by multiplying $E+\Span\{uv:u,v\in E\}$ by a coordinate character. Products are pointwise. The independence required by Lemma~\ref{l:rank} gives
\[
                 N\le t\left(r+\binom{r+1}2\right).
\]
Together with $N\le V(r)$ this yields both lower exponents.
\end{proof}

Thus the same local pair has exponent $2/5$ at the smallest coordinate scale and reaches $1/3$ with $O(N^{1/3})$ coordinates. This illustrates why an exponent for a fixed degree and number of bits must be accompanied by a description of the allowed labels.

\section{Questions beyond the construction}\label{sec:open}
Is $e_\lambda(N)=\Theta_\lambda(N^{1/3})$ for every fixed rational $\lambda>1$? At weight $5$, a degree-four witness on twelve bits would suffice. An exclusion at those parameters would leave open constructions of higher degree and matrices outside the restricted label regimes.

For a formulation with no coordinate budget, take finite matrices $Z$ over the real alphabet $\{0,1,-\lambda,1-\lambda\}$ and write
\[
 C_\lambda(r)=
 \max_{\rank Z\le r}
 \bigl(\rank[Z\ \ind_{\{Z<0\}}]-\rank Z\bigr)
 \qquad(\lambda>1),
\]
where the indicator is taken entrywise. As in \cite[Section~3]{P}, the polynomial argument of Lemma~\ref{l:rank} bounds this integer by $V(r)$, so the maximum exists. In fact
\[
             e_\lambda(N)=\min\{r:C_\lambda(r)\ge N\}.
\]
One direction follows from Lemma~\ref{l:rank}. Conversely select $N$ columns of the indicator independent modulo the column space of $Z$. Keep the corresponding columns of $Z$, so the residual space can only shrink. For the selected matrices put $X=\ind_{\{Z<0\}}$ and $Y=Z+\lambda X$, which is binary. A basis of rows of $[X\ Y]$ gives the claimed cost. At weight $5$ Theorem~\ref{t:cases} yields $C_5(r)=\Omega(r^{5/2})$. Any uniform lower bound of order $r^\beta$ with $\beta>5/2$ would lower the excess exponent below $2/5$.

\newpage
\appendix
\section{Reproducing the finite checks}\label{a:checks}
Three scripts in \texttt{anc/} use Python 3.10 or later and its standard library. Run each with assertions enabled. No solver, external input or random seed is needed.

\begin{description}[leftmargin=0pt,labelsep=0pt,labelwidth=0pt,style=nextline,font=\normalfont\ttfamily]
\item[templates.py] Contains all masks, including the seven-bit tables in \texttt{NEG7}, the nine-bit weight-three pair in \texttt{BITS31} and the weight-five mask in \texttt{H5}. The nine-bit initial signs indexed by $v$ over $8$ are stored using index $2v$ over $16$. Missing trivial signs are generated directly. The script checks projections, Walsh sums and multilinear degrees. It also tests the simplex construction for $R=2,4,8$ and mixed-block decoders for $(R,t)=(2,7),(4,9)$.
\item[low\_degree.py] Checks the exclusions in Theorem~\ref{t:small}. Both algorithms for each part share the mathematical reduction and generate extensions in different ways. The two modular computations also construct their four-bit coefficients separately.
\item[rank\_checks.py] Recomputes the weight-five sums directly from the same $H$ mask, checks \eqref{eq:extract} for its $210$ top terms, and verifies the counts in Example~\ref{ex:finite}. Other checks illustrate the rank results. For $h=2,3$ use all $h$-subsets of four coordinates, put $P$ equal to the sum of the bits in a label and use $H=\ind_{\{P\ge2\}}$, $J=1-P+2H$. Of the $65536$ row subsets, respectively $10720$ and $16816$ permit recovery, all with residual rank four. The program also checks the five-bit identity and an eighteen-label instance of Proposition~\ref{p:example}. None of these rank examples is used to infer an asymptotic statement.
\end{description}

\end{document}